\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{784032}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Area between returns},pdfauthor={Jaden Wong},pdfsubject={Height restrictions and extremal multiplicities for Dyck paths}}
\newtheorem{thm}{Theorem}[section]

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Lattice paths}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Area between returns\par}
\vspace{.55em}
\noindent{\Large Height restrictions and extremal multiplicities for Dyck paths\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A15}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
We condition a Dyck path on its semilength, its exact number of returns and an upper height bound. For area measured by the starting heights of up steps we determine the complete support, the endpoint counts and the coefficient one unit below the maximum. At height three the latter coefficient includes every split between two nontrivial excursions. At larger heights only the smallest split persists. We give an area polynomial for height three and tables of conditional modes and means for four ceilings.
\end{abstract}
\section{How returns constrain area}
A Dyck path takes steps $U=(1,1)$ and $D=(1,-1)$, starts at height zero, stays nonnegative and ends at zero. Write $n$ for its number of up steps. Count a return each time a down step reaches zero, including the final step. The path has $r$ returns precisely when it is a concatenation of $r$ nonempty excursions with no internal return. Require every height to be at most $h$. We take $1\le r\le n$ and $h\ge2$.

The area $A$ used here is the sum of the heights immediately before up steps. Thus $UUDDUD$ has area one while $UUUDDD$ has area three. For a fixed semilength this statistic also determines the ordinary geometric area beneath the path. Each up crossing from $j$ to $j+1$ has a matching down crossing of the same strip. Together they contribute $2j+1$, giving total geometric area $2A+n$.

Drube \cite{drube} treats return counts in the more general setting of raised $k$-Dyck paths. We concentrate on how a ceiling affects the coefficients close to the largest possible area in the ordinary case. The distinction between one long excursion and several shorter ones is particularly visible one step below the maximum.

\section{Encoding a single excursion}
Consider an excursion with $s+1$ up steps. Its first up step has starting height zero. Write $x_1,\ldots,x_s$ for the remaining starting heights, and set $H=h-1$. The conditions are
\[
 1\le x_i\le H,\qquad x_i\le x_{i-1}+1,\qquad x_0=0.
\]
Indeed the intervening down steps must number $x_{i-1}+1-x_i$. Conversely these numbers reconstruct the path up to the last up step, after which we descend to zero. Positivity prevents an earlier return. The empty sequence represents $UD$.

The minimum sum is $s$, attained only by all ones. The maximum is
\[
 f(s)=\sum_{i=1}^{s}\min(i,H).
\]
Each coordinate has the indicated upper bound, and all can take their bounds at once. There is also no missing intermediate sum. Starting with the maximum sequence, decrease the rightmost coordinate larger than one by a unit. Its left constraint only becomes easier, and its successor, if present, equals one. This produces every integer down to the minimum.

\section{Where the mass can go}
Put $t=n-r$. A choice of the excursion lengths is equivalent to an ordered list of $r$ nonnegative integers $s_j$ summing to $t$. These entries measure up steps beyond the required initial one in each excursion.
\begin{thm}
The set of possible areas is the entire integer interval
\[
 [L,B]=[t,f(t)].
\]
The lower coefficient is $\binom{n-1}{r-1}$. If $h\ge3$ and $t>0$ the upper coefficient is $r$. In the remaining cases the interval is a singleton.
\end{thm}
\begin{proof}
For positive $a,b$ the gain from combining their excess lengths is
\[
 f(a+b)-f(a)-f(b)
 =\sum_{i=1}^{b}\big(\min(a+i,H)-\min(i,H)\big).
\]
All terms are nonnegative, and the first is positive for $H\ge2$. Thus concentrating the excess gives the largest possible sum. The single excursion construction then realizes every intermediate area with the other excursions equal to $UD$. At the minimum each length list has precisely one path, and the lists are weak compositions of $t$ into $r$ parts. At the maximum in the strict case only the choice of the one positive part remains.
\end{proof}

\begin{thm}
Suppose $h\ge3$ and $t\ge2$. The number of paths of area $B-1$ is
\[
 r\max(1,t-H+1)+
 \binom r2
 \begin{cases}
 t-1 & H=2,\\
 1 & H\ge3,\ t=2,\\
 0 & H\ge3,\ t>2 .
 \end{cases}
\]
For a singleton support the coefficient below the maximum is zero.
\end{thm}
\begin{proof}
With just one positive part the maximum sequence must lose one unit at a single coordinate. Lowering a coordinate followed by a strict rise violates the next constraint. Every coordinate on the final plateau can be lowered, including its first, because its original height is at least two. If the sequence ends before reaching the ceiling only its last coordinate is available. These choices give the first summand.

With $q$ positive parts, merging repeatedly costs at least $q-1$ units of deficit by the previous proof. Thus only $q=2$ remains and both excursions must be individually maximal. For $H=2$, $f(a)=2a-1$ for positive $a$, so every split loses exactly one. Choose the two positions and the positive length excess of the earlier one. For $H\ge3$ a split with either part at least two loses at least two, as seen by taking that part as $a$ and inspecting the first term of the gain. This leaves only $a=b=1$.
\end{proof}

For $n=20$ and $r=3$ we have $t=17$. Under height three the first term contributes 48 and the second another 48. Raising the ceiling to four increases the maximum from 33 to 48 but decreases the count just below it to 45. The two coefficients refer to different area values.

\section{The complete polynomial at height three}
At $h=3$ the first entry of every nonempty sequence equals one. Each remaining entry may independently be one or two. Write $G_{n,r,h}(q)$ for the sum of $q^A$ over the allowed paths. For $t>0$ this gives
\[
 G_{n,r,3}(q)=q^t\sum_{j=1}^{\min(r,t)}
 \binom rj\binom{t-1}{j-1}(1+q)^{t-j}.
\]
The two binomial coefficients choose the occupied positions and their positive excesses. The remaining $t-j$ entries are independent binary choices. At $t=0$ the polynomial equals one. Conditional on $j$ occupied positions in a uniform path, the excess area above $t$ therefore has the binomial distribution with $t-j$ trials and equal success and failure probabilities. The mixing weights include the factor $2^{t-j}$, so sampling length lists uniformly generally gives a different law.

For other ceilings let $C_{n,h}$ be the area polynomial without a return constraint. Its initial conditions are $C_{0,h}=1$ and $C_{n,0}=0$ for $n>0$. Decomposing at the first return gives
\[
 C_{n,h}=\sum_{i=0}^{n-1}q^i C_{i,h-1}C_{n-1-i,h}.
\]
The enclosed path of semilength $i$ is raised by one, adding $i$ to its area. A suffix starts at zero. Requiring exactly $r$ returns changes the suffix factor to $G_{n-1-i,r-1,h}$, with zero returns permitted only for an empty suffix. These recurrences justify the coefficient computations in the tables.

\lead{Checks.}
A separate step-by-step traversal checks every coefficient through semilength ten at ceilings two through six. The program also checks the interval and the endpoint counts for each table. Means use the first derivative at one divided by the total, rounded to three decimals. Lean 4.19.0 checked elementary height, merge and sum identities twice. The path bijections, formulas and computations remain outside Lean. OpenAI Codex generated the paper and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{Semilength 20, ceiling 3}
Each row fixes the number of returns $r$. The column $B-1$ gives the count one unit below the maximum. Ties for the mode go to the smaller area.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$r$&paths&$L$&$B$&at $B-1$&mode&mean\\\midrule
1&262144&19&37&18&28&28.000\\
2&1376256&18&35&51&26&26.095\\
3&3735552&17&33&96&24&24.263\\
4&6909952&16&31&150&22&22.491\\
5&9708544&15&29&210&21&20.770\\
6&10961664&14&27&273&19&19.095\\
7&10282496&13&25&336&17&17.462\\
8&8182432&12&23&396&16&15.869\\
9&5597172&11&21&450&14&14.314\\
10&3317445&10&19&495&13&12.796\\
11&1710247&9&17&528&11&11.314\\
12&767103&8&15&546&10&9.869\\
13&298376&7&13&546&8&8.462\\
14&99911&6&11&525&7&7.095\\
15&28443&5&9&480&6&5.770\\
16&6748&4&7&408&4&4.491\\
17&1292&3&5&306&3&3.263\\
18&189&2&3&171&2&2.095\\
19&19&1&1&0&1&1.000\\
20&1&0&0&0&0&0.000\\
\bottomrule\end{tabular}\end{center}
\lead{Return counts.} Of the 63245986 paths under this ceiling, the largest group has $r=6$ and contains 10961664 paths. In this group the area takes 14 distinct values.
\clearpage\subsection*{Semilength 20, ceiling 4}
Each row fixes the number of returns $r$. The column $B-1$ gives the count one unit below the maximum. Ties for the mode go to the smaller area.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$r$&paths&$L$&$B$&at $B-1$&mode&mean\\\midrule
1&24157817&19&54&17&36&36.382\\
2&64093031&18&51&32&33&33.309\\
3&97776765&17&48&45&30&30.503\\
4&109837347&16&45&56&28&27.880\\
5&99657000&15&42&65&25&25.401\\
6&76496886&14&39&72&23&23.043\\
7&51013158&13&36&77&20&20.791\\
8&30034170&12&33&80&18&18.635\\
9&15764481&11&30&81&16&16.571\\
10&7416615&10&27&80&14&14.594\\
11&3133493&9&24&77&12&12.704\\
12&1187499&8&21&72&10&10.900\\
13&401882&7&18&65&8&9.185\\
14&120456&6&15&56&7&7.562\\
15&31548&5&12&45&6&6.037\\
16&7068&4&9&32&4&4.613\\
17&1309&3&6&17&3&3.299\\
18&189&2&3&171&2&2.095\\
19&19&1&1&0&1&1.000\\
20&1&0&0&0&0&0.000\\
\bottomrule\end{tabular}\end{center}
\lead{Return counts.} Of the 581130734 paths under this ceiling, the largest group has $r=4$ and contains 109837347 paths. In this group the area takes 30 distinct values.
\clearpage\subsection*{Semilength 20, ceiling 5}
Each row fixes the number of returns $r$. The column $B-1$ gives the count one unit below the maximum. Ties for the mode go to the smaller area.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$r$&paths&$L$&$B$&at $B-1$&mode&mean\\\midrule
1&193710245&19&70&16&44&44.000\\
2&344373773&18&66&30&39&39.688\\
3&383833287&17&62&42&35&35.869\\
4&333180372&16&58&52&32&32.379\\
5&243473055&15&54&60&28&29.140\\
6&155582691&14&50&66&25&26.108\\
7&88803176&13&46&70&22&23.259\\
8&45843086&12&42&72&19&20.576\\
9&21557736&11&38&72&16&18.050\\
10&9265980&10&34&70&14&15.676\\
11&3641484&9&30&66&12&13.454\\
12&1305045&8&26&60&10&11.383\\
13&424008&7&22&52&8&9.465\\
14&123648&6&18&42&7&7.701\\
15&31863&5&14&30&6&6.090\\
16&7084&4&10&16&4&4.626\\
17&1309&3&6&17&3&3.299\\
18&189&2&3&171&2&2.095\\
19&19&1&1&0&1&1.000\\
20&1&0&0&0&0&0.000\\
\bottomrule\end{tabular}\end{center}
\lead{Return counts.} Of the 1825158051 paths under this ceiling, the largest group has $r=3$ and contains 383833287 paths. In this group the area takes 46 distinct values.
\clearpage\subsection*{Semilength 20, ceiling 7}
Each row fixes the number of returns $r$. The column $B-1$ gives the count one unit below the maximum. Ties for the mode go to the smaller area.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$r$&paths&$L$&$B$&at $B-1$&mode&mean\\\midrule
1&993641216&19&99&14&56&56.344\\
2&1201823936&18&93&26&48&49.749\\
3&1001156976&17&87&36&41&43.967\\
4&690947256&16&81&44&35&38.785\\
5&420282805&15&75&50&30&34.091\\
6&231877287&14&69&54&26&29.824\\
7&117804960&13&63&56&22&25.945\\
8&55556402&12&57&56&19&22.429\\
9&24404805&11&51&54&16&19.257\\
10&9986295&10&45&50&14&16.406\\
11&3795242&9&39&44&12&13.856\\
12&1331745&8&33&36&10&11.577\\
13&427557&7&27&26&8&9.544\\
14&123970&6&21&14&7&7.725\\
15&31878&5&15&15&6&6.094\\
16&7084&4&10&16&4&4.626\\
17&1309&3&6&17&3&3.299\\
18&189&2&3&171&2&2.095\\
19&19&1&1&0&1&1.000\\
20&1&0&0&0&0&0.000\\
\bottomrule\end{tabular}\end{center}
\lead{Return counts.} Of the 4753200932 paths under this ceiling, the largest group has $r=2$ and contains 1201823936 paths. In this group the area takes 76 distinct values.
\clearpage\subsection*{Semilength 26, ceiling 3}
Each row fixes the number of returns $r$. The column $B-1$ gives the count one unit below the maximum. Ties for the mode go to the smaller area.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$r$&paths&$L$&$B$&at $B-1$&mode&mean\\\midrule
1&16777216&25&49&24&37&37.000\\
2&113246208&24&47&69&35&35.074\\
3&393216000&23&45&132&33&33.208\\
4&929562624&22&43&210&31&31.393\\
5&1672806400&21&41&300&30&29.621\\
6&2431254528&20&39&399&28&27.890\\
7&2958376960&19&37&504&26&26.194\\
8&3085885440&18&35&612&24&24.533\\
9&2804590080&17&33&720&23&22.903\\
10&2246410560&16&31&825&21&21.303\\
11&1598586000&15&29&924&20&19.732\\
12&1016258904&14&27&1014&18&18.190\\
13&579168825&13&25&1092&17&16.676\\
14&296408847&12&23&1155&15&15.190\\
15&136243125&11&21&1200&14&13.732\\
16&56160264&10&19&1224&12&12.303\\
17&20693590&9&17&1224&11&10.903\\
18&6780510&8&15&1197&9&9.533\\
19&1960420&7&13&1140&8&8.194\\
20&494640&6&11&1050&7&6.890\\
21&107205&5&9&924&5&5.621\\
22&19503&4&7&759&4&4.393\\
23&2875&3&5&552&3&3.208\\
24&324&2&3&300&2&2.074\\
25&25&1&1&0&1&1.000\\
26&1&0&0&0&0&0.000\\
\bottomrule\end{tabular}\end{center}
\lead{Return counts.} Of the 20365011074 paths under this ceiling, the largest group has $r=8$ and contains 3085885440 paths. In this group the area takes 18 distinct values.
\clearpage\subsection*{Semilength 26, ceiling 4}
Each row fixes the number of returns $r$. The column $B-1$ gives the count one unit below the maximum. Ties for the mode go to the smaller area.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$r$&paths&$L$&$B$&at $B-1$&mode&mean\\\midrule
1&7778742049&25&72&23&48&48.382\\
2&25565098825&24&69&44&45&45.204\\
3&47451535140&23&66&63&42&42.271\\
4&64334676820&22&63&80&39&39.512\\
5&70271066850&21&60&95&37&36.888\\
6&65018495610&20&57&108&34&34.376\\
7&52493539700&19&54&119&32&31.961\\
8&37691103980&18&51&128&29&29.634\\
9&24376788765&17&48&135&27&27.385\\
10&14325516225&16&45&140&25&25.211\\
11&7695078160&15&42&143&23&23.108\\
12&3792658140&14&39&144&21&21.072\\
13&1718790282&13&36&143&19&19.103\\
14&716681126&12&33&140&17&17.200\\
15&274736220&11&30&135&15&15.362\\
16&96610472&10&27&128&13&13.590\\
17&31043955&9&24&119&11&11.887\\
18&9062613&8&21&108&9&10.253\\
19&2383664&7&18&95&8&8.691\\
20&558290&6&15&80&7&7.204\\
21&114513&5&12&63&5&5.797\\
22&20075&4&9&44&4&4.471\\
23&2898&3&6&23&3&3.230\\
24&324&2&3&300&2&2.074\\
25&25&1&1&0&1&1.000\\
26&1&0&0&0&0&0.000\\
\bottomrule\end{tabular}\end{center}
\lead{Return counts.} Of the 423644304722 paths under this ceiling, the largest group has $r=5$ and contains 70271066850 paths. In this group the area takes 40 distinct values.
\clearpage\subsection*{Semilength 26, ceiling 5}
Each row fixes the number of returns $r$. The column $B-1$ gives the count one unit below the maximum. Ties for the mode go to the smaller area.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$r$&paths&$L$&$B$&at $B-1$&mode&mean\\\midrule
1&141214768241&25&94&22&59&59.000\\
2&298120066292&24&90&42&54&54.421\\
3&387033068553&23&86&60&50&50.345\\
4&388074261254&22&82&76&46&46.596\\
5&326684256650&21&78&90&42&43.094\\
6&240703981257&20&74&102&39&39.790\\
7&159024349092&19&70&112&36&36.656\\
8&95645583420&18&66&120&33&33.671\\
9&52895825820&17&62&126&30&30.823\\
10&27077885590&16&58&130&27&28.103\\
11&12885754948&15&54&132&24&25.504\\
12&5714766912&14&50&132&21&23.022\\
13&2364461711&13&46&130&19&20.654\\
14&912395918&12&42&126&17&18.400\\
15&327831195&11&38&120&15&16.259\\
16&109348744&10&34&112&13&14.232\\
17&33700579&9&30&102&11&12.320\\
18&9532314&8&26&90&9&10.524\\
19&2451437&7&22&76&8&8.843\\
20&565790&6&18&60&7&7.278\\
21&115080&5&14&42&5&5.824\\
22&20097&4&10&22&4&4.477\\
23&2898&3&6&23&3&3.230\\
24&324&2&3&300&2&2.074\\
25&25&1&1&0&1&1.000\\
26&1&0&0&0&0&0.000\\
\bottomrule\end{tabular}\end{center}
\lead{Return counts.} Of the 2138834994142 paths under this ceiling, the largest group has $r=4$ and contains 388074261254 paths. In this group the area takes 61 distinct values.
\clearpage\subsection*{Semilength 26, ceiling 7}
Each row fixes the number of returns $r$. The column $B-1$ gives the count one unit below the maximum. Ties for the mode go to the smaller area.
\begin{center}\renewcommand{\arraystretch}{0.96}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$r$&paths&$L$&$B$&at $B-1$&mode&mean\\\midrule
1&1573688313856&25&135&20&77&77.343\\
2&2105524862976&24&129&38&69&70.066\\
3&1921628057856&23&123&54&62&63.688\\
4&1446882662528&22&117&68&56&57.932\\
5&959274863240&21&111&80&50&52.656\\
6&577756145232&20&105&90&44&47.774\\
7&321682252101&19&99&98&39&43.237\\
8&167339754084&18&93&104&35&39.011\\
9&81873317502&17&87&108&31&35.073\\
10&37827912770&16&81&110&27&31.408\\
11&16540401845&15&75&110&24&28.004\\
12&6848901642&14&69&108&21&24.852\\
13&2683677192&13&63&104&19&21.942\\
14&993128766&12&57&98&17&19.264\\
15&345939615&11&51&90&15&16.806\\
16&112885696&10&45&80&13&14.554\\
17&34286654&9&39&68&11&12.493\\
18&9611550&8&33&54&9&10.605\\
19&2459645&7&27&38&8&8.876\\
20&566370&6&21&20&7&7.287\\
21&115101&5&15&21&5&5.826\\
22&20097&4&10&22&4&4.477\\
23&2898&3&6&23&3&3.230\\
24&324&2&3&300&2&2.074\\
25&25&1&1&0&1&1.000\\
26&1&0&0&0&0&0.000\\
\bottomrule\end{tabular}\end{center}
\lead{Return counts.} Of the 9221050139566 paths under this ceiling, the largest group has $r=2$ and contains 2105524862976 paths. In this group the area takes 106 distinct values.

\end{document}